\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=1.05in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The deletion distance of Shor's word code from finite completion}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Z}{\mathbb Z}
\newcommand{\G}{\Z/n\Z}
\newcommand{\gap}{\mathbin{\circ}}
\title{The deletion distance of Shor's word code\\from finite completion}
\hypersetup{pdfauthor={PeiFeng Zeng}}
\author{PeiFeng Zeng\quad\small\href{https://orcid.org/0009-0005-4672-9619}{ORCID: 0009-0005-4672-9619}}
\date{}
\begin{document}
\maketitle
\vspace{-2.6em}
\begin{abstract}
Shor's sixteen-word code is known to admit no finite maximal completion. We determine how many of its words can be retained in a finite maximal binary code. The maximum is thirteen, even if the completion is required to be factorizable. Among completions attaining the maximum, the smallest exponent $n$ for which the completion contains $a^n$ is sixteen. At that order the retained subset is unique. We give a completion with 57 words and a finite certificate of unique decipherability. A common tiling obstruction excludes 556 of the 560 thirteen-word subsets at every order. For three of the other subsets we give necessary divisibility conditions, without deciding existence. Lean 4 proofs accompany the results.
\end{abstract}

\section{The extremal question}
A binary code is a set of nonempty words on $\{a,b\}$ for which concatenation of finite lists of codewords is injective. A finite completion of a set is a finite code containing it that is maximal under inclusion among binary codes. Its \emph{order} is the unique $n>0$ with $a^n$ in the code; it is not the number of codewords. For a finite set $M$ write $[M]$ for the sum of its words in the free associative ring. A completion is \emph{factorizable} if $1-[M]=[P](1-a-b)[S]$ for finite sets of words $P,S$, now allowing the empty word.

Write $(i,j)=a^iba^j$. The code $C$ of Shor~\cite{Shor} has the following rows of right exponents:
\[
\begin{array}{c|cccc}
i&0&3&8&11\\\hline
j&A_0=\{0,1,7,13,14\}&B_0=\{0,2,4,6\}&D_0=B_0&F_0=\{0,1,2\}.
\end{array}
\]
Problem 1 on p.~65 of~\cite{Book} asks whether $C$ admits a finite completion. For background on cyclic factorizations and bayonet codes see Cordero~\cite{Cordero}. The public manuscript~\cite{r5}, Corollary \texttt{c:shor}, rules out even a particular five-word subset. That negative answer is prior work. We ask for the least number of deletions that makes completion possible. Avoiding one forbidden subset does not settle this question.

\begin{theorem}\label{main}
The largest size of a completable subset of $C$ is $13$, also with the factorizability requirement. The least order at this size is $16$. The only subset of size $13$ admitting that order is
\[
 T=C\setminus\{(0,0),(0,14),(11,1)\}.
\]
The uniqueness concerns $T$, not its completion.
\end{theorem}

\section{Gaps available across different products}
Let $U\subseteq C$ have a completion of order $n$. We recall precisely the inputs from~\cite{r5}, Lemmas \texttt{l:necessary}, \texttt{l:border} and \texttt{l:parity}. The single-$b$ words of the completion give $n$ distinct residue pairs in $G^2$, $G=\G$, so $n\ge |U|$. Their table $X$ generates a family under the joins
\[
 Z\gap_r W=\{(i,l):(i,j)\in Z,\ (k,l)\in W,\ j+k=r\},\quad r\in G.
\]
Each internal choice is unique. There are common borders $P,Q\subseteq G$: for each table $Z$ the rectangles $(i+P)\times(j+Q)$ indexed by $Z$ partition $G^2$. For fixed $t$ take the left exponents $i$ in $Z$ with $t-j\in Q$; for fixed $s$ take the right exponents $l$ in $W$ with $s-k\in P$. Every such left set $L$ and right set $R$ satisfy $L\oplus R=G$, meaning unique representation as a sum. Indeed, representing $(s,t)$ in the rectangles for $W\gap_r Z$ gives exactly one pair with $l+i=r$, for each $r$.

Thus differences in one column give left gaps and differences in one row give right gaps, even across tables. A left gap $d$ lets us turn a pair in $X$ whose right exponents differ by $d$ into a left gap equal to the difference of its left exponents: append the two same-column witnesses in the opposite order, using a common join parameter. We take absolute gaps, choosing orientations as needed. We use this only when the resulting left gap is nonzero modulo $n$.

\begin{lemma}\label{force}
If $|U|\ge 13$, left gaps $3$ and $8$ are available.
\end{lemma}
\begin{proof}
Write $A,B,D,F$ for the four surviving rows. At most three words have been deleted. Since $B_0=D_0$ has size four, $B\cap D$ is nonempty, giving left gap $5$. Pair right exponents in rows $0,3$ as $(0,0),(1,6),(7,2)$, and in rows $8,11$ as $(0,0),(2,2),(6,1)$. The six pairs share no words and each right gap is zero or five. At least one pair survives, yielding left gap $3$ either directly or by the join above. Interchanging rows $3,8$ in this argument gives left gap $8$.
\end{proof}

\begin{lemma}\label{parity}
Suppose $L\oplus R=G$. Nonzero gaps on opposite sides cannot have the same greatest common divisor with $n$. If $L$ has an odd gap $d$ and $R$ has a nonzero gap $2^k d$ with $k\ge1$, then $n$ is even and $L$ is the unique side having equally many even and odd elements.
\end{lemma}
\begin{proof}
Multiplying one factor by a unit preserves the tiling. Indeed the product of the two indicator polynomials vanishes at every nontrivial $n$th root of unity, and a unit power preserves the zeros of each factor there by cyclotomic irreducibility. At the trivial root the product remains $n$, so Fourier inversion gives the assertion. Two gaps with the same gcd with $n$ are related by a unit: solve on each prime-power factor after dividing out the common prime power, then use the Chinese remainder theorem. Equal nonzero gaps contradict uniqueness. In particular $n$ cannot be odd in the second assertion.

Write $n=2^e m$ with $m$ odd and $e\ge1$. Use coordinates modulo $m$ and $2^e$. By the parity lemma of~\cite{r5}, exactly one side is balanced. Split each side by the parity $i$ of its second coordinate and replace $2z+i$ by $z$. Either slice of the balanced side tiles the smaller group with the disjoint union of the other two slices, even after independent translations of the latter in the second coordinate.

If $R$ were balanced, its gap witnesses would stay distinct in a single slice. Those of $L$ lie in different slices. Translate them so that their second-coordinate difference equals the compressed difference for $R$. Their first-coordinate difference is still $d$ modulo $m$. Multiply the translated union by the unit acting as $2^k$ in the first coordinate and as the identity in the second. This group is cyclic, so the tiling persists, but now both factors have a common nonzero gap. This contradiction proves the lemma.
\end{proof}

\section{Exclusion and order bounds}
If $|U|\ge13$ and there is a right gap $6$ or $12$, Lemmas~\ref{force} and~\ref{parity} force a left set to be balanced, using left gap $3$. Every right set tiles with this left set, so no right set is balanced. In particular a right gap $1$ is impossible: against left gap $8$ it would force the right set to be balanced. More generally an odd right gap coprime to $n$ is impossible. Multiply that right set by the inverse of the gap modulo $n$. The multiplier is odd and preserves its parity counts and its tiling with the left set exhibiting gap $8$, giving the same contradiction.

Eliminating all gaps $6,12$ requires at least two deletions in $\{1,7,13\}$ in row zero and one from each pair $\{0,6\}$ in rows $3,8$. This exceeds the budget. To eliminate gap $1$ one must hit both $\{0,1\}$ and $\{13,14\}$ in row zero, and hit both consecutive pairs in row $11$. Thus three deletions are necessary. With exactly three, necessarily
\[
 B=B_0,\quad D=D_0,\quad F=\{0,2\},\quad
 A=\{u,7,v\},\qquad u\in\{0,1\},\quad v\in\{13,14\}.
\]
This excludes $\binom{16}{3}-4=556$ subsets. Each of the four remaining candidates has a right gap $4$, so comparing it with left gap $8$ forces $8\mid n$. Each odd prime gap in $A$ divides $n$ by the odd-gap argument. We obtain the following necessary divisors:
\[
\begin{array}{c|cccc}
(u,v)&(0,13)&(0,14)&(1,13)&(1,14)\\\hline
\text{divisor of }n&728&56&8&728.
\end{array}
\]
As $n\ge13$, the least possible order is at least $16$, and only $T$ can attain it. We do not decide existence in the other three cases.

\section{A completion at the lower bound}
Write $[I]=\sum_{i\in I}a^i$ for integer sets, and put $D=1+a^2+a^4+a^6$. In the free ring set
\[
 P=1+a+a^8+a^9+b(1+a^5+a^6),\qquad S=(1+ab)D.
\]
Direct expansion of $1+P(a+b-1)S$ gives
\begin{align*}
[M]={}&a^{16}+b(a+a^3+a^7+a^{13})+(a^3+a^8+a^{11})bD\\
 &+(a+a^8+a^9)babD+b(1+a^2+a^5+a^8)bD\\
 &+b(1+a^5+a^6)babD.
\end{align*}
All coefficients are zero or one, with $1+4+12+12+16+12=57$ words. The single-$b$ terms contain $T$. To check unique decipherability use the following set of 58 nonempty residuals:
\begin{align*}
[R]={}&[\{2,4,6,10,12,14\}]+[\{1,2,4,5,6,7,9\}]bD\\
 &+[\{2,3,4,5,6,7\}]babD.
\end{align*}
For word sets define $X^{-1}Y=\{z:xz\in Y\text{ for some }x\in X\}$. The finite checks are
\[
 M^{-1}M\subseteq R\cup\{1\},\qquad M^{-1}R\subseteq R,\qquad R^{-1}M\subseteq R,
\]
where $1$ denotes the empty word. They can be reproduced for each ordered pair of lists by looping over $x$ in the first and $y$ in the second, testing whether $y$ starts with $x$, and checking the remaining suffix in the indicated set. The companion proof checks all three. After removing a common initial list from two putative distinct parses, the first cancellation leaves a nonempty residual. Subsequent cancellations cannot give the empty word, contradicting equality. Thus $M$ is a code. Substitution $a=b=1/2$ gives Kraft sum one; the Kraft--McMillan inequality forbids adding any word. This proves maximality and completes Theorem~\ref{main}.

\section{Verification and methodology}
In the ancillary sources, \texttt{ShorSharp.lean} proves the maximum, the factorizable maximum, the minimum deletion count, the optimum order and uniqueness of the retained minimizer. The exclusion count and necessary divisors are in \texttt{ShorNoncompletion.lean}; \texttt{ShorWitness.lean} checks the construction, including the word multiplicities and residual certificate. The formal proofs establish the needed tiling facts without taking the cited papers as axioms. Run the commands in \texttt{anc/index.json} from the extracted root with Elan and Python 3.10 or later. The separate script \texttt{check\_witness.py} checks the explicit finite construction only.

OpenAI Codex (GPT-5 family) performed most of the mathematical development, proof checking, literature searches, Lean formalization and drafting. The work has not been checked by a human. Machine checks concern the formal statements only and do not establish priority.

\end{document}